\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\renewcommand{\needspace}[1]{\Needspace*{#1}}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\cO}{\mathcal{O}}
\newcommand{\fn}{\mathfrak{n}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\Qbar}{\overline{\Q}}
\newcommand{\Fbar}{\overline{\F}}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Nm}{N}
\crefname{enumi}{hypothesis}{hypotheses}\Crefname{enumi}{Hypothesis}{Hypotheses}

\begin{document}

\title[$\SL_2(\F_{29})$ and $\SL_2(\F_{31})$ are Galois groups over $\Q$]{$\texorpdfstring{\boldsymbol{\mathrm{SL}_2(\mathbb{F}_{29})}}{SL₂(F₂₉)}$ and $\texorpdfstring{\boldsymbol{\mathrm{SL}_2(\mathbb{F}_{31})}}{SL₂(F₃₁)}$ are Galois groups over $\texorpdfstring{\boldsymbol{\mathbb{Q}}}{Q}$}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{\href{mailto:manvirjaswal@icloud.com}{manvirjaswal@icloud.com}}
\urladdr{\url{https://manvirjaswal.github.io}}
\date{January 3, 2027}
\hypersetup{pdftitle={SL₂(F₂₉) and SL₂(F₃₁) are Galois groups over Q},pdfauthor={Manvir Jaswal},pdfkeywords={Inverse Galois problem, even Galois representations, Bianchi groups, torsion in cohomology}}

\begin{abstract}
We show that $\SL_2(\F_{29})$ is the Galois group of a totally real Galois extension of $\Q$ unramified outside $7$, $13$ and $29$, and that $\SL_2(\F_{31})$ is the Galois group of one unramified outside $2$, $11$ and $31$. The same method gives a new realization of $\SL_2(\F_{23})$, by an extension unramified outside $11$, $13$ and $23$. The extensions come from torsion classes in the cohomology of Bianchi groups, over $\Q(\sqrt{-7})$ with coefficients modulo $29$ and over $\Q(\sqrt{-11})$ with coefficients modulo $31$ and modulo $23$. For the fields $\Q(\sqrt{-\ell})$ of class number one with $\ell\ge7$ we give a criterion for such a class to yield an $\SL_2(\F_p)$-extension of $\Q$. If the Hecke eigenvalues of the class are fixed by complex conjugation and the Galois representation that Scholze attaches to it has large image, a twist of that representation extends to the absolute Galois group of $\Q$, and a condition on the eigenvalues at two inert primes shows the extended representation to be even.
\end{abstract}

\maketitle
\contents

\section{Introduction}\label{sec:intro}

Let $p\ge 5$ be a prime and write $G_F=\Gal(\Qbar/F)$ for a number field $F$. A Galois extension of $\Q$ with group $\SL_2(\F_p)$ is the same thing as a surjective homomorphism $\rho\colon G_\Q\to\SL_2(\F_p)$. The only involution of $\SL_2(\F_p)$ is $-I$, so $\rho$ sends complex conjugation to $\pm I$, and $\rho$ is an even representation. The two-dimensional representations of $G_\Q$ that modular forms provide are odd, which is one reason why $\SL_2(\F_p)$ is harder to reach than its quotient $\PSL_2(\F_p)$. Zywina~\cite{Zywina} proved that $\PSL_2(\F_p)$ is a Galois group over $\Q$ for every $p\ge 5$. For $p\ge 11$ his extension is cut out by the projective image of an odd representation, attached to a modular form \cite[\S8.2]{Zywina}, and complex conjugation acts on it nontrivially. Such a field lies in no $\SL_2(\F_p)$-extension of $\Q$, because the $\PSL_2(\F_p)$-subfield of an $\SL_2(\F_p)$-extension is totally real.

The primes at which $\SL_2(\F_p)$ is known to be a Galois group over $\Q$ are few. Sonn~\cite{Sonn} realized $\SL_2(\F_5)$, Mestre~\cite{MestreSL27} realized $\SL_2(\F_7)$ and Kl\"uners~\cite{Klueners} realized $\SL_2(\F_{11})$. Calegari~\cite[Theorem~1.4]{CalegariEvenII} constructed a surjective even representation $G_\Q\to\SL_2(\F_{11})$ with no geometric deformations, by embedding a totally real $\PSL_2(\F_{11})$-field in an $\SL_2(\F_{11})$-field by means of a theorem of B\"oge~\cite{Boege}. Karab{\i}y{\i}k~\cite{Karabiyik} realized $\SL_2(\F_{13})$ and $\SL_2(\F_{19})$ by constructing totally real $\PSL_2(\F_p)$-fields to which B\"oge's criterion \cite[Satz~1]{Boege} for the embedding problem applies. That criterion is stated for $p\equiv\pm 3\pmod 8$, so it says nothing at $p=17$, $23$ or $31$. Tanaka~\cite{Tanaka} realized $\SL_2(\F_{17})$ through a tower of fields constructed without an embedding criterion, and Meghezzi~\cite{Meghezzi} gave an explicit polynomial with Galois group $\SL_2(\F_{23})$. At $p=23$ \cref{thm:main} gives another realization, by the criterion of \cref{thm:criterion}. We know of no other realization of $\SL_2(\F_{29})$ or of $\SL_2(\F_{31})$, and of no realization of $\SL_2(\F_p)$ for any prime $p\ge37$.

\begin{theorem}\label{thm:main}
For each prime $p$ of the table there is a totally real Galois extension $L/\Q$ with $\Gal(L/\Q)\cong\SL_2(\F_p)$ that is unramified outside the set $\Sigma$.
\begin{center}
\begin{tabular}{ccccc}
\toprule
$p$&$K$&$\fn$&$k$&$\Sigma$\\
\midrule
$23$&$\Q(\sqrt{-11})$&$(13)$&$15$&$\{11,13,23\}$\\
$29$&$\Q(\sqrt{-7})$&$(13)$&$21$&$\{7,13,29\}$\\
$31$&$\Q(\sqrt{-11})$&$(2)$&$27$&$\{2,11,31\}$\\
\bottomrule
\end{tabular}
\end{center}
The extension is obtained from \cref{thm:criterion}, applied over the field $K$ with the ideal $\fn$ and the integer $k$ of the table.
\end{theorem}

Let $p=31$. At $2$ the inertia groups of $L$ are cyclic of order $1$ or $31$ (\cref{prop:two}), and at $11$ the ramification is at most tame, because $11$ does not divide the order $29760$ of $\SL_2(\F_{31})$. So if $L$ were unramified at $31$, its root discriminant would be less than $2\cdot11=22$, whereas Poitou's unconditional lower bound for the root discriminants of totally real fields \cite[(16)]{Poitou} exceeds $60$ in degree $29760$. Hence $L$ is ramified at $31$. We do not determine its inertia groups at $11$ or at $31$. For $p=23$ and $p=29$ we do not determine the ramification of $L$ at $p$: the same comparison gives nothing there, because $11\cdot13$ and $7\cdot13$ exceed Poitou's bound in every degree.

The even representations behind \cref{thm:main} do not come from polynomials or from the embedding problem. They come from torsion in the cohomology of Bianchi groups. Over an imaginary quadratic field $K$ a representation of $G_K$ has no parity, and the cohomology of the Bianchi group $\PSL_2(\cO_K)$ and of its congruence subgroups carries a great deal of torsion~\cite{SengunTorsion}. Figueiredo~\cite{Figueiredo} asked whether the restriction to $G_K$ of an even representation of $G_\Q$ is seen in this cohomology, and found three examples with values in $\SL_2(\Fbar_3)$. Torrey~\cite[\S5.2]{Torrey} computed the level and the predicted weights for the first of them, and \c{S}eng\"un \cite[\S11.1]{SengunSurvey} and Calegari and Venkatesh \cite[\S8.5]{CalegariVenkatesh} took the question up for larger $p$. Calegari and Venkatesh searched at level one over $\Q(\sqrt{-2})$ and $\Q(\sqrt{-11})$ and found one even representation, of projective image $A_4$ at $p=163$. In all of these works the even representation of $G_\Q$ is known independently, from a number field, and its restriction to $G_K$ is matched with a class in the cohomology. Here we go the other way. We start from a torsion class, take the representation of $G_K$ that Scholze~\cite{Scholze} attaches to it, and descend it to an even representation of $G_\Q$ with image $\SL_2(\F_p)$. The descent is a general statement, which we formulate next.

Let $\ell\in\{7,11,19,43,67,163\}$ and $K=\Q(\sqrt{-\ell})$, with ring of integers $\cO$. Then $\cO$ is a principal ideal domain, $\cO^\times=\{\pm1\}$, and $-1$ is not a square in $\cO/(\sqrt{-\ell})=\F_\ell$. Hence every prime $v\nmid\ell$ of $\cO$ has exactly one generator that is a square modulo $\sqrt{-\ell}$, and we denote it by $\pi_v$. For a rational prime $q$ that is inert in $K$ this generator is $\pi_{(q)}=-q$. Let $p\ge5$ be a prime that splits in $K$, and fix a prime $\fp$ of $\cO$ above $p$, so that $\cO/\fp=\F_p$. Let $\fn\subset\cO$ be an ideal prime to $p\ell$ with $\bar\fn=\fn$, and let $\Gamma_0(\fn)\subset\GL_2(\cO)$ be the group of matrices whose lower left entry lies in $\fn$. For $k\ge0$ let
\begin{equation}\label{eq:Wn}
W_k=\Sym^k(\F_p^2)\otimes\Sym^k(\F_p^2),\qquad \gamma\longmapsto \det(\gamma)\cdot\Sym^k(\gamma)\otimes\Sym^k(\bar\gamma)\pmod{\fp},
\end{equation}
a representation of $\GL_2(\cO)$, and indeed of the semigroup of matrices over $\cO$ with determinant prime to $p$. For a prime $v\nmid\fn p\ell$ let $T_v$ be the Hecke operator of the double coset $\Gamma_0(\fn)\diag(\pi_v,1)\Gamma_0(\fn)$ on $H^1(\Gamma_0(\fn),W_k)$. By a Hecke eigenclass we mean a nonzero $x\in H^1(\Gamma_0(\fn),W_k)$ that is an eigenvector of every $T_v$, and we write its eigenvalues as
\begin{equation}\label{eq:av}
T_vx=(\pi_v\bmod\fp)\,a_v\,x,\qquad a_v\in\F_p .
\end{equation}
With this normalization $a_v$ is the trace of an arithmetic Frobenius element at $v$ in a twist $\rho_K$ of the Galois representation attached to the eigenclass (\cref{prop:rhoK}), for split and inert $v$ alike.

\begin{theorem}\label{thm:criterion}
Let $\ell$, $K$, $p$, $\fp$ and $\fn$ be as above, let $k$ be odd, and let $(a_v)$ be the eigenvalues \eqref{eq:av} of a Hecke eigenclass in $H^1(\Gamma_0(\fn),W_k)$. Suppose that
\begin{enumerate}
\item\label{hyp:fixed} $a_{\bar v}=a_v$ for every prime $v\nmid\fn p\ell$ of $\cO$;
\item\label{hyp:image} there are primes $v_1,v_2\nmid\fn p\ell$ of degree one such that the orders $m_1,m_2$ of the elements $r_1,r_2\in\F_{p^2}^\times$ defined by $r_i+r_i^{-1}+2=a_{v_i}^2/\Nm(v_i)^{k+1}$, the ratios of the two eigenvalues of $\rho_K(\Frob_{v_i})$, satisfy $m_1,m_2\ge3$ and $\max(m_1,m_2)\ge6$, and their least common multiple divides neither $p-1$ nor $p+1$;
\item\label{hyp:inert} there are rational primes $q_1,q_2\nmid\Nm(\fn)p$, inert in $K$, such that $a_{(q_1)}-2q_1^{\,k+1}$ and $a_{(q_2)}-2q_2^{\,k+1}$ are nonzero and exactly one of them is a square in $\F_p$.
\end{enumerate}
Then there is a totally real Galois extension $L/\Q$ with $\Gal(L/\Q)\cong\SL_2(\F_p)$ that is unramified outside the primes dividing $\Nm(\fn)p\ell$.
\end{theorem}

\Cref{hyp:image,hyp:inert} concern four eigenvalues. \Cref{hyp:fixed} concerns all of them, but it can also be established by a finite computation. Calegari and Venkatesh proved, for trivial coefficients, that the generalized eigenspace of a system of eigenvalues which is fixed by complex conjugation and does not come from a base change has dimension at least two \cite[Corollary~8.1.2]{CalegariVenkatesh}, so the space to look at is a plane. If $a_{\bar v}=a_v$ for the primes $v$ of a finite set of primes not dividing $\fn p\ell$ that is stable under conjugation, and the common generalized eigenspace of the corresponding operators $T_v$, for their eigenvalues \eqref{eq:av} on the eigenclass, is a plane on which one of them is not semisimple, then \cref{hyp:fixed} holds at every prime (\cref{prop:fixed}). The point is that whatever commutes with a nonzero nilpotent endomorphism of a plane has a single eigenvalue.

The proof of \cref{thm:criterion} has two parts, and the second is where the idea lies. The first produces the representation. The twist by the determinant in \eqref{eq:Wn} places the eigenclass in the part of the cohomology of the Bianchi group on which $\diag(-1,1)$ acts by $-1$ (\cref{lem:sign}), where one expects the systems fixed by complex conjugation to give even representations (\cref{rem:local}). The twist also presents that part as the cohomology of $\Gamma_0(\fn)$ with coefficients in the reduction of an algebraic representation of $\operatorname{Res}_{\cO/\Z}\GL_2$, so that Scholze's theorem \cite[Corollary~5.4.3]{Scholze} applies to the eigenclass. For imaginary quadratic fields that theorem is unconditional \cite[Remark~5.4.6]{Scholze}. It gives a semisimple representation of $G_K$, unramified outside $\fn p\ell$, whose Frobenius polynomials are given by the Hecke eigenvalues. The assignment $v\mapsto\pi_v\bmod\fp$ is a ray class character of $K$ of conductor dividing $\sqrt{-\ell}\,\fp$, and after a twist by a character of $G_K$ made from it and from the cyclotomic character we obtain
\[
\rho_K\colon G_K\to\GL_2(\Fbar_p),\qquad \tr\rho_K(\Frob_v)=a_v,\quad \det\rho_K(\Frob_v)=\Nm(v)^{k+1}\qquad(v\nmid\fn p\ell).
\]
That $v\mapsto\pi_v\bmod\fp$ is a character forces the sign in $\pi_{(q)}=-q$ at an inert prime, on which the second part depends.

The second part is the descent. By \cref{hyp:fixed} and the Chebotarev density theorem $\rho_K$ is isomorphic to its conjugate under complex conjugation, and \cref{hyp:image} shows, through Dickson's list of the subgroups of $\PSL_2(\F_p)$, that $\rho_K$ is absolutely irreducible with projective image $\PSL_2(\F_p)$. So $\rho_K$ extends to a representation $\rho$ of $G_\Q$, the only other extension is $\rho\otimes\chi_K$ with $\chi_K$ the quadratic character of $K/\Q$, and
\[
\det\rho=\omega^{k+1}\qquad\text{or}\qquad\det\rho=\chi_K\,\omega^{k+1},
\]
where $\omega$ is the mod $p$ cyclotomic character. As $k$ is odd, $\rho$ is even in the first case and odd in the second. The two determinants agree on $G_K$, so no Frobenius element of $G_K$ at a split prime tells them apart. An inert prime $q$ does. The square of a Frobenius element at $q$ in $G_\Q$ is a Frobenius element at $(q)$ in $G_K$, whence
\begin{equation}\label{eq:inert}
\bigl(\tr\rho(\Frob_q)\bigr)^2=a_{(q)}+2\det\rho(\Frob_q)=a_{(q)}\pm2q^{\,k+1},
\end{equation}
with the sign $+$ in the even case and $-$ in the odd case. In either case the nonzero values of the left side of \eqref{eq:inert}, as $q$ runs over the inert primes, lie in a single square class of $\F_p^\times$ (proof of \cref{prop:descent}). \Cref{hyp:inert} says that with the sign $-$ they do not. Therefore $\det\rho=\omega^{k+1}$, $\rho$ is even, and a twist of $\rho$ by a character maps $G_\Q$ onto $\SL_2(\F_p)$ and complex conjugation to $I$. Conversely, primes $q_1,q_2$ as in \cref{hyp:inert} exist exactly when the extensions of $\rho_K$ are even (\cref{rem:converse}).

The row $p=31$ of \cref{thm:main} is the case $\ell=11$, $p=31$, $\fn=(2)$ and $k=27$ of \cref{thm:criterion}. Here $H^1(\Gamma_0(\fn),W_k)$ has dimension $6$, while the first cohomology of $\Gamma_0(\fn)$ with the corresponding coefficients in characteristic zero vanishes (\cref{prop:data}\textup{(d)}). So the whole space is torsion: its classes come from torsion in the integral cohomology, and none of their systems of eigenvalues occurs in characteristic zero. There is a Hecke eigenclass with
\begin{equation}\label{eq:data}
a_v=9\ \ (\Nm v=3),\qquad a_v=13\ \ (\Nm v=5),\qquad a_{(7)}=0,\qquad a_{(13)}=23,
\end{equation}
the first two at both primes of the given norm. The common generalized eigenspace of the four operators $T_v$ with $\Nm v\in\{3,5\}$, for the eigenvalues $(\pi_v\bmod\fp)\,a_v$ given by \eqref{eq:data}, is a plane on which none of them is semisimple, so the test above gives \cref{hyp:fixed}. These data satisfy the hypotheses of \cref{thm:criterion}, as we check in \cref{sec:31}.

The rows $p=23$ and $p=29$ are the cases $\ell=11$, $\fn=(13)$, $k=15$ and $\ell=7$, $\fn=(13)$, $k=21$ of \cref{thm:criterion}. In each the common generalized eigenspace of the operators $T_v$ at the primes of norm $3$ and $5$ (for $p=23$) or of norm $2$ (for $p=29$), for their eigenvalues on the eigenclass, is a plane on which none of them is semisimple, so the same test gives \cref{hyp:fixed}; and again the first cohomology in characteristic zero vanishes, so these classes are torsion too. The data and the check of the other two hypotheses are in \cref{sec:31}.

\begin{corollary}\label{cor:tower}
Let $p$ and $L$ be as in \cref{thm:main}. There are totally real Galois extensions $L=L_1\subset L_2\subset\cdots$ of $\Q$ with $\Gal(L_m/\Q)\cong\SL_2(\Z/p^m\Z)$ for every $m\ge1$, all unramified outside one finite set of primes.
\end{corollary}

This follows from Ramakrishna's lifting theorem \cite[Corollary~1(a)]{Ramakrishna}, as in \cite[Corollary~5.1]{Karabiyik}. By a theorem of Calegari \cite[Theorem~1.1]{CalegariEvenII}, none of the resulting representations $G_\Q\to\SL_2(\Z_p)$ is potentially semistable at $p$ with distinct Hodge--Tate weights, and the same holds for every lift of $G_\Q\to\Gal(L/\Q)$ to characteristic zero that is unramified outside finitely many primes (\cref{sec:tower}).

The class \eqref{eq:data} was found by a search over $\Q(\sqrt{-7})$ and $\Q(\sqrt{-11})$, at the levels $(1)$, $(2)$ and $(3)$ and, over $\Q(\sqrt{-7})$, also $(5)$, for the primes $17\le p\le61$ that split in $K$ and odd $k\le p-2$. At the levels other than $(1)$ the range of $k$ was cut, for some $p$, at a bound that depends on the level and on $p$ and lies between $19$ and $39$. It is the only class found there at which the hypotheses of \cref{thm:criterion} could be verified. Every other system of eigenvalues found is moved by complex conjugation at one of the pairs of conjugate primes computed, except two over $\Q(\sqrt{-11})$ at the level $(1)$ with $p=37$, for which the orders in \cref{hyp:image} are at most $3$ at every prime computed. At each split prime $v$ computed, that order is the order of a Frobenius element at $\Nm(v)$ in the totally real quartic field of discriminant $(11\cdot37)^2$ defined by $x^4-2x^3-9x^2-x+3$, whose Galois closure has group $A_4$. The classes at $p=23$ and $p=29$ were found by a search at further levels, with odd $k$. For $p=23$ it covered the levels $(4)$, $(6)$, $(7)$, $(8)$ and $(13)$ over $\Q(\sqrt{-11})$ and $(4)$, $(5)$, $(6)$, $(8)$, $(11)$ and $(13)$ over $\Q(\sqrt{-7})$, with $k\le21$. For $p=29$ it covered, over $\Q(\sqrt{-7})$, the levels $(4)$, $(5)$ and $(6)$ with $k\le27$, $(10)$ with $k\le19$ and $(13)$ with $k\le25$. Every other system of eigenvalues found there is moved by complex conjugation at one of the pairs of conjugate primes computed.

Several things remain open. For none of the three primes do we know a polynomial with splitting field $L$, and we do not know one of degree $64$ with Galois group $\SL_2(\F_{31})$; here $64$ is the least degree of a faithful permutation representation of $\SL_2(\F_{31})$, on the cosets of a subgroup of order $31\cdot15$, because a subgroup of even order contains $-I$. For $\SL_2(\F_{29})$ the least such degree is $120$, the index of a subgroup of order $29\cdot7$, and we do not know a polynomial of that degree either. And we know no reason why classes satisfying the hypotheses of \cref{thm:criterion} should exist for infinitely many $p$.

\Cref{sec:setup} describes the cohomology groups and their Hecke operators and deduces the representation $\rho_K$ from Scholze's theorem. \Cref{sec:criterion} proves \cref{thm:criterion} and the finite test for \cref{hyp:fixed}. \Cref{sec:31} gives the classes of \cref{thm:main}, one prime at a time, and for $p=31$ the inertia groups of $L$ at $2$, and \cref{sec:tower} proves \cref{cor:tower}.

\subsection*{Computations}
The cohomology groups and the Hecke operators of \cref{sec:31} were computed from the presentations of $\PSL_2(\cO)$ recalled there, in exact arithmetic modulo $p$ and, for the vanishing in characteristic zero, modulo the auxiliary prime named there. The computation takes a few minutes at $p=31$, about half an hour at $p=23$ and about forty minutes at $p=29$. The deposit \cite{Record} contains the programs, the matrices of the Hecke operators they give, and a PARI/GP script that checks the hypotheses of \cref{thm:criterion} from these matrices.

\section{The cohomology and its Galois representations}\label{sec:setup}

We keep $\ell$, $K$, $\cO$, $p$, $\fp$ and $\fn$ as in the introduction. This section fixes the Hecke operators on $H^1(\Gamma_0(\fn),W_k)$, relates them to the operators on the cohomology of Bianchi groups with which one computes, and attaches to a Hecke eigenclass the representation $\rho_K$ of the introduction (\cref{prop:rhoK}).

\subsection{Hecke operators}
Let $\kappa\colon\cO\to\F_p$ be the reduction modulo $\fp$ and $\bar\kappa(x)=\kappa(\bar x)$. For $x\in\cO$ prime to $\sqrt{-\ell}$ let $\varepsilon(x)=\pm1$ be the Legendre symbol of $x$ modulo $\sqrt{-\ell}$. Thus $\varepsilon(-1)=-1$ and $\varepsilon(\bar x)=\varepsilon(x)$, the generator $\pi_v$ of a prime $v\nmid\ell$ is the one with $\varepsilon(\pi_v)=1$, and $\pi_{\bar v}=\overline{\pi_v}$. At an inert prime $q$ we have $(q/\ell)=-1$, whence $\pi_{(q)}=-q$.

Write $\Gamma=\Gamma_0(\fn)$, and let $\Delta$ be the semigroup of matrices $\beta\in M_2(\cO)$ whose lower left entry lies in $\fn$ and whose determinant is prime to $\fn p$. The action \eqref{eq:Wn} is
\begin{equation}\label{eq:action}
\beta\longmapsto\kappa(\det\beta)\,\Sym^k\kappa(\beta)\otimes\Sym^k\bar\kappa(\beta)\qquad(\beta\in\Delta),
\end{equation}
and we write $V_k$ for the same space with the action $\beta\mapsto\Sym^k\kappa(\beta)\otimes\Sym^k\bar\kappa(\beta)$, without the determinant. For $\beta\in\Delta$ write $\Gamma\beta\Gamma=\bigsqcup_i\beta_i\Gamma$. If $f\colon\Gamma\to W_k$ is a cocycle and $g\in\Gamma$, then $g\beta_i=\beta_{j(i)}h_i$ with $h_i\in\Gamma$ and $i\mapsto j(i)$ a permutation, and
\begin{equation}\label{eq:hecke}
\bigl([\Gamma\beta\Gamma]f\bigr)(g)=\sum_i\beta_{j(i)}\cdot f(h_i)
\end{equation}
defines the Hecke operator of $\Gamma\beta\Gamma$ on $H^1(\Gamma,W_k)$. It is the composite of a restriction, a conjugation and a transfer, as in \cite[\S3.2]{FGT}. For a prime $v=(\pi)\nmid\fn p\ell$ we put
\[
T_v=[\Gamma\diag(\pi,1)\Gamma],\qquad S_v=[\Gamma\pi\Gamma]=\kappa(\pi)^2\Nm(v)^k .
\]
Neither depends on the generator $\pi$, because $\diag(-1,1)\in\Gamma$. The operators $T_v$ commute with one another.

The literature on Bianchi groups works with subgroups of $\PSL_2(\cO)$, where the Hecke operator at $v$ depends on a generator of $v$ through a sign. The next lemma makes the translation. Let $\Gamma^1=\Gamma\cap\SL_2(\cO)$ and $\delta=\diag(-1,1)$. Since $-I$ acts trivially on $V_k$ and $p$ is odd, $H^1(\Gamma^1,V_k)$ is the cohomology of the image of $\Gamma^1$ in the Bianchi group $\PSL_2(\cO)$.

\begin{lemma}\label{lem:sign}
\begin{enumerate}
\item Restriction to $\Gamma^1$ identifies $H^1(\Gamma,W_k)$ with the $(-1)$-eigenspace of the involution $f\mapsto\bigl(g\mapsto\delta\cdot f(\delta g\delta)\bigr)$ of $H^1(\Gamma^1,V_k)$.
\item Let $\pi\in\cO$ be prime to $\fn p\ell$ and generate a prime $v$. The set $\Delta_\pi$ of $\beta\in\Delta$ with $\det\beta=\pi$ is a finite union $\bigsqcup_i\beta_i\Gamma^1$, and \eqref{eq:hecke} with these $\beta_i$ acting through $V_k$ defines an operator $T_\pi$ on $H^1(\Gamma^1,V_k)$. On the eigenspace of \textup{(a)} we have $T_v=\kappa(\pi)\,T_\pi$, and in particular $T_{-\pi}=-T_\pi$.
\end{enumerate}
\end{lemma}

\begin{proof}
The determinant maps $\Gamma$ onto $\{\pm1\}$ with kernel $\Gamma^1$, and $\kappa(\det\gamma)=\det\gamma$ for $\gamma\in\Gamma$, so $W_k$ restricts to $V_k$ on $\Gamma^1$. As $p$ is odd, the Hochschild--Serre sequence identifies $H^1(\Gamma,W_k)$ with the invariants of $\Gamma/\Gamma^1$ in $H^1(\Gamma^1,W_k)$. The generator $\delta$ of the quotient acts on a cocycle by $g\mapsto W_k(\delta)f(\delta^{-1}g\delta)$, and $W_k(\delta)=-V_k(\delta)$, which gives \textup{(a)}. For \textup{(b)}, the cosets $\beta\Gamma$ with $\beta\in\Delta$ of determinant $\pm\pi$ correspond to the sublattices $\beta\cO^2\subset\cO^2$ with quotient $\cO/v$, that is, to the points of $\mathbb{P}^1(\cO/v)$. As $\pi$ is prime to $\fn$, the group $\Gamma^1$ maps onto $\SL_2(\cO/v)$ and permutes them transitively, so $\Gamma\diag(\pi,1)\Gamma$ consists of all $\beta\in\Delta$ of determinant $\pm\pi$. Every coset $\beta\Gamma$ in it contains elements of determinant $\pi$, and these form one coset of $\Gamma^1$. Hence $\Gamma\diag(\pi,1)\Gamma=\bigsqcup_i\beta_i\Gamma$ with the $\beta_i$ of the statement. For $g\in\Gamma^1$ the elements $h_i$ in \eqref{eq:hecke} have determinant one, and $W_k(\beta_j)=\kappa(\pi)V_k(\beta_j)$.
\end{proof}

By \cref{lem:sign} the eigenvalue $a_v$ of \eqref{eq:av} is the eigenvalue of the operator $T_{\pi_v}$ on Bianchi cohomology, taken at the generator $\pi_v$. This is the form in which the eigenvalues are computed in \cref{sec:31}.

\subsection{The Galois representation}
Let $\omega$ be the mod $p$ cyclotomic character, and let $\Frob_v$ denote an arithmetic Frobenius element at $v$.

\begin{proposition}\label{prop:rhoK}
Let $k\ge0$ and let $(a_v)$ be the eigenvalues \eqref{eq:av} of a Hecke eigenclass in $H^1(\Gamma_0(\fn),W_k)$. There is a continuous semisimple representation $\rho_K\colon G_K\to\GL_2(\Fbar_p)$, unramified outside the primes dividing $\fn p\ell$ and unique up to isomorphism, such that
\begin{equation}\label{eq:frob}
\tr\rho_K(\Frob_v)=a_v,\qquad\det\rho_K(\Frob_v)=\Nm(v)^{k+1}
\end{equation}
for every prime $v\nmid\fn p\ell$ of $\cO$. In particular $\det\rho_K=\omega^{k+1}|_{G_K}$.
\end{proposition}

\begin{proof}
Let $S$ be the set of primes of $K$ dividing $\fn p\ell$, and let $U=\prod_vU_v\subset\GL_2(\widehat\cO)$ be the group of matrices whose lower left entry lies in $\fn\widehat\cO$. Since $K$ has class number one and $\det U=\widehat\cO^\times$, strong approximation gives $\GL_2(\mathbb{A}_K^\infty)=\GL_2(K)\,U$, and the locally symmetric space of level $U$ is the single quotient $\Gamma\backslash\mathbb{H}^3$ of hyperbolic three-space, taken as an orbifold as in \cite[\S5.4]{Scholze}. As $p$ splits in $K$, the group $\operatorname{Res}_{\cO/\Z}\GL_2$ becomes $\GL_2\times\GL_2$ over $\Z_p$, and $\xi=(\Sym^k\otimes\det)\boxtimes\Sym^k$ is an algebraic representation of it on a lattice whose reduction, restricted to $\Gamma$, is $W_k$. Because $\mathbb{H}^3$ is contractible, the cohomology of the local system of $\xi$ modulo $p$ in degree one is $H^1(\Gamma,W_k)$. For $v\notin S$ with uniformizer $\varpi_v$, the double cosets of $\diag(\varpi_v,1)$ and of $\varpi_v$ in $\GL_2(K_v)$ act on it as the operators $T_v$ and $S_v$ of \eqref{eq:hecke}. Indeed, both actions are defined on $H^i(\Gamma,M)$ for every $i$ and every module $M$ over the semigroup $\Delta$, and both are morphisms of $\delta$-functors in $M$. In degree $0$ they agree, because the coset representatives in $\GL_2(K_v)/U_v$ can be taken in $\GL_2(K)\cap\prod_{w\ne v}U_w$, where they are the $\beta_i$ of \eqref{eq:hecke}. Now $M$ embeds, as a $\Delta$-module, in $\operatorname{Hom}_\Z(\Z[\Delta],M)$, and since $\Gamma$ acts freely on $\Delta$ this is a product of coinduced $\Gamma$-modules, on which $H^i(\Gamma,-)$ vanishes for $i>0$. So the functors $H^i(\Gamma,-)$ are effaceable on $\Delta$-modules, and the two actions agree in every degree.

The set $S$ is stable under complex conjugation, contains the primes above $p$ and the ramified prime, and consists of all primes of $K$ above a set of rational primes. So Scholze's theorem \cite[Corollary~5.4.3]{Scholze} applies, unconditionally by \cite[Remark~5.4.6]{Scholze}, and gives a continuous semisimple $\sigma\colon G_K\to\GL_2(\Fbar_p)$, unramified outside $S$, whose Frobenius polynomial at $v\notin S$ is $1-q^{3/2}t_1X+q^3t_2X^2$. Here $q=\Nm(v)$, and $t_1,t_2$ are the eigenvalues of the elements of the spherical Hecke algebra at $v$ that the Satake isomorphism sends to the elementary symmetric polynomials in the Satake parameters $X_1,X_2$. The characteristic function of the double coset of $\diag(\varpi_v,1)$ is sent to $q^{1/2}(X_1+X_2)$ and that of $\varpi_v$ to $X_1X_2$. With \eqref{eq:av} and the value of $S_v$, the Frobenius polynomial of $\sigma$ at $v$ is therefore
\begin{equation}\label{eq:sigma}
1-q\,\kappa(\pi_v)\,a_v\,X+q^{\,k+3}\kappa(\pi_v)^2X^2 .
\end{equation}

The point is now that $\psi\colon v\mapsto\kappa(\pi_v)$ is a character. For any generator $\alpha$ of an ideal prime to $p\ell$ the value $\varepsilon(\alpha)\kappa(\alpha)$ depends only on the ideal, it is multiplicative, and $\psi(v)=\varepsilon(\pi_v)\kappa(\pi_v)$. So $\psi$ is a character of the ray class group of $K$ of conductor $\sqrt{-\ell}\,\fp$, and by class field theory there is a continuous character $\lambda\colon G_K\to\F_p^\times$, unramified outside $p\ell$, whose value at the Frobenius elements used in \eqref{eq:sigma} is $\Nm(v)\psi(v)$. The Frobenius polynomial of $\sigma\otimes\lambda^{-1}$ at $v$ is $1-a_vX+\Nm(v)^{k+1}X^2$. In \cite{Scholze} Frobenius elements are geometric, so $\rho_K=(\sigma\otimes\lambda^{-1})^\vee$ satisfies \eqref{eq:frob}. Uniqueness, and the equality $\det\rho_K=\omega^{k+1}|_{G_K}$, follow from the Chebotarev density theorem and the Brauer--Nesbitt theorem.
\end{proof}

The Hecke action, the Satake parameters and the Frobenius elements can be normalized in other ways. Another choice replaces the pair of eigenvalues of $(T_v,S_v)$ by that of $(T_vS_v^{-1},S_v^{-1})$, or $\sigma$ by its dual, and then $\lambda$ by another character of the form $\psi^{\pm1}\omega^j$. The quotient $(\tr\sigma)^2/\det\sigma$ at a Frobenius element is $a_v^2/\Nm(v)^{k+1}$ in every case, and \cref{hyp:image} of \cref{thm:criterion} involves the $a_v$ only through it. \Cref{hyp:fixed} is unchanged when $\pi_v$ and $\pi_{\bar v}$ are replaced by $-\pi_v$ and $-\pi_{\bar v}$. Only \cref{hyp:inert} rests on the choice of the generator, $\pi_{(q)}=-q$ at the inert primes, and that choice is forced: with $q$ in place of $-q$ at the inert primes alone, $v\mapsto\pi_v\bmod\fp$ would be the character $\psi$ times a function equal to $1$ at every split prime and $-1$ at every inert prime, and no character of $G_K$ has that form, because the Frobenius elements at the split primes are dense.

\section{The criterion}\label{sec:criterion}

We prove \cref{thm:criterion}. \Cref{lem:image} obtains the image of $\rho_K$ from \cref{hyp:image}, \cref{prop:descent} is the descent from $K$ to $\Q$, and \cref{prop:fixed} is the finite test for \cref{hyp:fixed}. The descent uses nothing about the origin of the representation, and we state it for an arbitrary imaginary quadratic field.

\begin{lemma}\label{lem:image}
Let $k$ be odd and let $\rho_K$ be the representation of \cref{prop:rhoK}. If \cref{hyp:image} of \cref{thm:criterion} holds, then $\rho_K$ is absolutely irreducible, it is conjugate to a representation with values in $\GL_2(\F_p)$, and its projective image is $\PSL_2(\F_p)$.
\end{lemma}

\begin{proof}
By \eqref{eq:frob} and the Chebotarev density theorem the trace and the determinant of $\rho_K$ have values in $\F_p$. Let $\alpha,\beta$ be the eigenvalues of $\rho_K(\Frob_{v_i})$. Then $\alpha/\beta+\beta/\alpha+2=a_{v_i}^2/\Nm(v_i)^{k+1}$, so $\alpha/\beta=r_i^{\pm1}$. As $m_i\ge3$ we have $\alpha\ne\beta$, and the image of $\rho_K(\Frob_{v_i})$ in $\operatorname{PGL}_2(\Fbar_p)$ has order $m_i$.

Suppose that $\rho_K$ is reducible, so that $\rho_K=\chi_1\oplus\chi_2$. The Frobenius automorphism $x\mapsto x^p$ of $\Fbar_p$ preserves the trace and the determinant, hence permutes $\chi_1$ and $\chi_2$. If it fixes them, $\chi_1/\chi_2$ has values in $\F_p^\times$. If it exchanges them, $\chi_1/\chi_2=\chi_1^{1-p}$ with $\chi_1^{p^2}=\chi_1$. The order of the character $\chi_1/\chi_2$ then divides $p-1$ or $p+1$, and it is divisible by $m_1$ and $m_2$, which \cref{hyp:image} excludes. So $\rho_K$ is absolutely irreducible. Its trace has values in $\F_p$, and it can be realized over $\F_p$. The determinant $\omega^{k+1}$ is a square because $k$ is odd, so the projective image $H$ lies in $\PSL_2(\F_p)$. By Dickson's classification \cite[Kapitel~II, Hauptsatz~8.27]{Huppert} a proper subgroup of $\PSL_2(\F_p)$ fixes a point of $\mathbb{P}^1(\F_p)$, or lies in a dihedral group of order $p-1$ or $p+1$, or is isomorphic to a subgroup of $A_4$, $S_4$ or $A_5$. The first is excluded by irreducibility. In a dihedral group of order $p\pm1$ the elements of order at least $3$ lie in the cyclic subgroup of order $(p\pm1)/2$, which would make the least common multiple of $m_1$ and $m_2$ a divisor of $p\pm1$. The elements of $S_4$ and $A_5$ have order at most $5$, and $\max(m_1,m_2)\ge6$. Hence $H=\PSL_2(\F_p)$.
\end{proof}

\begin{proposition}\label{prop:descent}
Let $K$ be an imaginary quadratic field with quadratic character $\chi_K$, let $p\ge5$ be a prime, $m$ an even integer, and $\Sigma$ a finite set of rational primes containing $p$ and the primes ramified in $K$. Let $r\colon G_K\to\GL_2(\F_p)$ be a continuous representation, unramified outside the primes above $\Sigma$, with $\det r=\omega^m|_{G_K}$ and with projective image $\PSL_2(\F_p)$, and suppose that $r$ is isomorphic to its conjugate $r^c\colon g\mapsto r(cgc^{-1})$ under a complex conjugation $c$. For a rational prime $q\notin\Sigma$ that is inert in $K$ put $a_q=\tr r(\Frob_{(q)})$. Suppose that there are two such primes $q_1,q_2$ for which $a_{q_1}-2q_1^{\,m}$ and $a_{q_2}-2q_2^{\,m}$ are nonzero and exactly one of them is a square in $\F_p$. Then:
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item $r$ extends to a representation $\rho\colon G_\Q\to\GL_2(\F_p)$ with $\det\rho=\omega^m$ and $\rho(c)=\pm I$;
\item for one $j\in\{0,1\}$ the representation $\rho\otimes\omega^{-m/2}\chi_K^{\,j}$ maps $G_\Q$ onto $\SL_2(\F_p)$ and $c$ to $I$, and its kernel cuts out a totally real Galois extension of $\Q$ with group $\SL_2(\F_p)$ that is unramified outside $\Sigma$;
\item $a_q+2q^m$ is a square in $\F_p$ for every inert prime $q\notin\Sigma$.
\end{enumerate}
\end{proposition}

\begin{proof}
The representation $r$ is absolutely irreducible, since its projective image is. Choose $A\in\GL_2(\Fbar_p)$ with $r(cgc^{-1})=Ar(g)A^{-1}$ for all $g\in G_K$. As $c^2=1$, the matrix $A^2$ commutes with $r$ and is a scalar, and we scale $A$ so that $A^2=I$. Then $\rho(g)=r(g)$ and $\rho(cg)=Ar(g)$ define a representation $\rho\colon G_\Q\to\GL_2(\Fbar_p)$ extending $r$. If $\rho'$ is any extension of $r$, then $\rho'(c)$ has the property that defines $A$, so $\rho'(c)=\pm A$ and $\rho'$ is $\rho$ or $\rho\otimes\chi_K$. The characters of $G_\Q$ that restrict to $\omega^m$ on $G_K$ are $\omega^m$ and $\chi_K\omega^m$. Thus
\begin{equation}\label{eq:twodets}
\det\rho=\omega^m\qquad\text{or}\qquad\det\rho=\chi_K\omega^m,
\end{equation}
and the alternative is the same for both extensions.

Let $\varphi$ be the Frobenius automorphism of $\Fbar_p$. Since $r$ has entries in $\F_p$, the representation $\rho^\varphi$ is again an extension of $r$, so that
\begin{equation}\label{eq:phi}
\rho^\varphi=\rho\qquad\text{or}\qquad\rho^\varphi=\rho\otimes\chi_K .
\end{equation}
Now let $q\notin\Sigma$ be inert in $K$ and $t_q=\tr\rho(\Frob_q)$. The element $\Frob_q^2$ is a Frobenius element at $(q)$ in $G_K$, and $\tr(X^2)=(\tr X)^2-2\det X$ for a $2\times2$ matrix $X$, so
\begin{equation}\label{eq:tq}
t_q^2=a_q+2\det\rho(\Frob_q),\qquad\det\rho(\Frob_q)=\pm q^m,
\end{equation}
with the sign $+$ in the first case of \eqref{eq:twodets} and $-$ in the second, because $\chi_K(\Frob_q)=-1$. In the first case of \eqref{eq:phi} we have $t_q\in\F_p$, and $t_q^2$ is zero or a square in $\F_p^\times$. In the second case $t_q^p=\chi_K(\Frob_q)t_q=-t_q$, so that if $t_q\ne0$ then $(t_q^2)^{(p-1)/2}=t_q^{\,p-1}=-1$ and $t_q^2$ is not a square. In either case the nonzero values $t_q^2$, for $q$ inert and outside $\Sigma$, lie in one square class of $\F_p^\times$.

If $\det\rho=\chi_K\omega^m$, then $t_q^2=a_q-2q^m$ by \eqref{eq:tq}, and the hypothesis on $q_1$ and $q_2$ contradicts what was just proved. Hence $\det\rho=\omega^m$. As $m$ is even, $\det\rho(c)=1$, and $\rho(c)^2=I$ with $p$ odd gives $\rho(c)=\pm I$. So $A$ is a scalar, $\rho$ has values in $\GL_2(\F_p)$, and \textup{(i)} is proved. Then $t_q\in\F_p$, and \eqref{eq:tq} gives \textup{(iii)}.

For \textup{(ii)} put $\rho'=\rho\otimes\omega^{-m/2}\chi_K^{\,j}$. It has determinant one, and $\rho'(c)=(-1)^{m/2+j}\rho(c)$ is $I$ for one choice of $j$. The group $\rho'(G_K)\subset\SL_2(\F_p)$ has projective image $\PSL_2(\F_p)$. A subgroup $H$ of $\SL_2(\F_p)$ with $H\cdot\{\pm I\}=\SL_2(\F_p)$ has even order, so it contains an involution, and the only involution of $\SL_2(\F_p)$ is $-I$. Therefore $\rho'(G_K)=\SL_2(\F_p)$, and $\rho'$ is surjective. Every complex conjugation is conjugate to $c$ and lies in the kernel of $\rho'$, so the field cut out by $\rho'$ is totally real. For a prime outside $\Sigma$ the inertia groups lie in $G_K$, where $r$, $\omega$ and $\chi_K$ are unramified.
\end{proof}

\begin{remark}\label{rem:converse}
The hypothesis on $q_1$ and $q_2$ does not miss an even extension. Suppose, in the situation of \cref{prop:descent} without that hypothesis, that an extension $\rho$ of $r$ has $\det\rho=\omega^m$. Then $\rho(c)=\pm I$ as in the proof, and $a_q-2q^m=t_q^2-4\det\rho(\Frob_q)$ is the discriminant of the characteristic polynomial of $\rho(\Frob_q)$. The commutator subgroup of $r(G_K)$ is $\SL_2(\F_p)$, so the coset $\rho(G_\Q\smallsetminus G_K)=\pm r(G_K)$, which equals $r(G_K)$ because $-I\in\SL_2(\F_p)\subset r(G_K)$, contains elements whose discriminant is a nonzero square and elements whose discriminant is not a square. Both kinds occur at inert primes. To see this we apply the Chebotarev density theorem in the compositum of $K$ with the field cut out by $\rho$, to the elements of its Galois group on which $\chi_K=-1$. These are the Frobenius elements at the inert primes, their images under $\rho$ make up the coset above, and so each kind of element is $\rho(\Frob_q)$ for a set of inert primes $q$ of positive density. So primes $q_1,q_2$ as in \cref{prop:descent} exist exactly when the extensions of $r$ are even.
\end{remark}

\begin{proof}[Proof of \cref{thm:criterion}]
Let $\rho_K$ be the representation of \cref{prop:rhoK}. By \cref{lem:image} we may take it with values in $\GL_2(\F_p)$ and its projective image is $\PSL_2(\F_p)$. For a prime $v\nmid\fn p\ell$ the element $c\Frob_vc^{-1}$ is a Frobenius element at $\bar v$, so $\rho_K^c$ has trace $a_{\bar v}$ and determinant $\Nm(v)^{k+1}$ at $\Frob_v$. By \cref{hyp:fixed} and the uniqueness in \cref{prop:rhoK}, $\rho_K^c\cong\rho_K$. At an inert prime $q\nmid\Nm(\fn)p$ the trace of $\rho_K(\Frob_{(q)})$ is $a_{(q)}$ by \eqref{eq:frob}. So \cref{prop:descent} applies with $r=\rho_K$, $m=k+1$ and $\Sigma$ the set of primes dividing $\Nm(\fn)p\ell$, by \cref{hyp:inert}.
\end{proof}

\begin{remark}\label{rem:local}
\Cref{hyp:inert} stands in for local information at the prime $v=(\sqrt{-\ell})$, where the level is maximal. Suppose that the representation $\sigma$ in the proof of \cref{prop:rhoK} were unramified at $v$. Since $\psi$ has conductor $\sqrt{-\ell}\,\fp$, the inertia group at $v$ would then act on $\rho_K$ through the scalar character of order two that corresponds to $\varepsilon$. Let $\rho$ be an extension of $\rho_K$ to $G_\Q$ and $\tau$ a generator of the tame inertia at $\ell$ in $G_\Q$. Then $\tau^2$ generates the tame inertia at $v$, so $\rho(\tau)^2=-I$, and $\rho(\tau)$ is conjugate to $\rho(\tau)^\ell=-\rho(\tau)$ because $\ell\equiv3\pmod 4$. So $\rho(\tau)$ has the eigenvalues $i$ and $-i$, and $\det\rho$ is unramified at $\ell$. As $\chi_K$ is ramified at $\ell$, this forces $\det\rho=\omega^{k+1}$ in \eqref{eq:twodets}: the representation $\rho$ would be even, and by \cref{rem:converse} \cref{hyp:inert} would hold for some pair of inert primes. The prime $v$ is ramified over $\Q$, so it lies outside the primes at which Scholze's theorem describes $\sigma$, and we do not use this.
\end{remark}

It remains to reduce \cref{hyp:fixed} to a finite computation. Put $T'_v=\kappa(\pi_v)^{-1}T_v$, so that $a_v$ is the eigenvalue of $T'_v$ on the eigenclass. By \cref{lem:sign}\textup{(b)} this is the operator $T_{\pi_v}$ on Bianchi cohomology.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:fixed}
Let $k\ge0$ and let $(a_v)$ be the eigenvalues of a Hecke eigenclass $x\in H^1(\Gamma_0(\fn),W_k)$. Let $P$ be a finite set of primes of $\cO$ not dividing $\fn p\ell$, stable under complex conjugation, with $a_{\bar v}=a_v$ for $v\in P$, and let $V$ be the common generalized eigenspace of the operators $T'_v$, $v\in P$, for the eigenvalues $a_v$. If $V$ has dimension two and some $T'_v$ with $v\in P$ is not semisimple on $V$, then $a_{\bar v}=a_v$ for every prime $v\nmid\fn p\ell$.
\end{proposition}

\begin{proof}
Let $\iota$ exchange the two factors of $V_k=\Sym^k(\F_p^2)\otimes\Sym^k(\F_p^2)$. Then $\iota V_k(\beta)\iota=V_k(\bar\beta)$ for $\beta\in\Delta$, and since the elements of $\Gamma$ have determinant $\pm1$, also $\iota W_k(\gamma)\iota=W_k(\bar\gamma)$ for $\gamma\in\Gamma$. As $\bar\fn=\fn$, entrywise conjugation preserves $\Gamma$, and $C\colon f\mapsto\bigl(g\mapsto\iota f(\bar g)\bigr)$ is an automorphism of $H^1(\Gamma,W_k)$. Take the representatives $\beta_i$ of $\Gamma\diag(\pi_v,1)\Gamma$ of determinant $\pi_v$. Their conjugates represent $\Gamma\diag(\pi_{\bar v},1)\Gamma$ and have determinant $\pi_{\bar v}$, and $\iota W_k(\beta_i)\iota=\kappa(\pi_v)\kappa(\pi_{\bar v})^{-1}W_k(\bar\beta_i)$ by \eqref{eq:action}. Inserting this in \eqref{eq:hecke} gives
\begin{equation}\label{eq:CT}
C\,T'_v\,C^{-1}=T'_{\bar v}\qquad(v\nmid\fn p\ell).
\end{equation}
By \eqref{eq:CT} and the assumptions on $P$ we have $C(V)=V$. The class $x$ lies in $V$, so $Cx\in V$, and $T'_v(Cx)=a_{\bar v}\,Cx$ for every $v$ by \eqref{eq:CT}. Let $N\ne0$ be the nilpotent part of an operator $T'_v$, $v\in P$, that is not semisimple on the plane $V$. Every $T'_v$ preserves $V$ and commutes with $N$, and the commutant of a nonzero nilpotent endomorphism $N$ of a plane consists of the $a+bN$ with $a,b$ scalars, each of which has the single eigenvalue $a$. So $T'_v$ has on $V$ the one eigenvalue $a_v$, and $a_{\bar v}=a_v$.
\end{proof}

\section{The eigenclasses}\label{sec:31}

We verify the hypotheses of \cref{thm:criterion} for the classes of \cref{thm:main}, beginning with $p=31$.

\subsection*{The prime 31}
We take $\ell=11$, so $K=\Q(\sqrt{-11})$ and $\cO=\Z[w]$ with $w=(1+\sqrt{-11})/2$, and $p=31$, which splits in $K$. Let $\fp$ be the kernel of $\kappa\colon\cO\to\F_{31}$, $w\mapsto10$. Let $\fn=(2)$, a prime of $\cO$, and $k=27$. The primes of norm $3$ are generated by $-w$ and $w-1$, those of norm $5$ by $-1-w$ and $w-2$, and these four generators are squares modulo $\sqrt{-11}$. The primes $7$, $13$, $17$, $19$, $29$ and $41$ are inert in $K$.

\begin{proposition}\label{prop:data}
Let $\Gamma=\Gamma_0((2))\subset\GL_2(\cO)$ and $W=W_{27}$.
\begin{enumerate}
\item The space $H^1(\Gamma,W)$ has dimension $6$ over $\F_{31}$.
\item The common generalized eigenspace $V$ of the operators $T'_v$ at the four primes $v$ of norm $3$ and $5$, for the eigenvalues $9,9,13,13$, has dimension $2$. In a basis of $V$ these operators are
\begin{equation}\label{eq:matrices}
T'_{(-w)}=\begin{pmatrix}24&22\\25&25\end{pmatrix},\ \
T'_{(w-1)}=\begin{pmatrix}25&9\\6&24\end{pmatrix},\ \
T'_{(-1-w)}=\begin{pmatrix}20&2\\22&6\end{pmatrix},\ \
T'_{(w-2)}=\begin{pmatrix}6&29\\9&20\end{pmatrix}.
\end{equation}
\item For the inert primes $q=7,13,17,19,29,41$ the operator $T'_{(q)}$ acts on $V$ as the scalar $a_{(q)}$ of \cref{tab:inert}.
\item The prime $1000033$ splits in $K$, and with a prime of $\cO$ above it in place of $\fp$ the group $H^1(\Gamma,W_{27})$ vanishes. Hence the first cohomology of $\Gamma$ with the corresponding coefficients in characteristic zero vanishes, since its dimension is at most that of the same cohomology modulo any prime of $\cO$.
\end{enumerate}
\end{proposition}

\begin{table}[ht]
\caption{Eigenvalues at inert primes, modulo $31$.}\label{tab:inert}
\begin{tabular}{lrrrrrr}
\toprule
$q$&7&13&17&19&29&41\\
\midrule
$a_{(q)}$&0&23&15&12&12&7\\
$a_{(q)}-2q^{28}$&24&14&21&15&27&20\\
\bottomrule
\end{tabular}
\end{table}

Each matrix in \eqref{eq:matrices} is its eigenvalue $9$ or $13$ plus a nonzero matrix of square zero. So $V$ contains exactly one line of Hecke eigenclasses, and its eigenvalues are those of \eqref{eq:data}. Adding the matrices at conjugate primes gives $T'_v+T'_{\bar v}=2a_v$ on $V$: the nilpotent parts at $v$ and $\bar v$ are opposite. In other words $T'_{\bar v}$ is the adjugate of $T'_v$. In characteristic zero, Finis, Grunewald and Tirao found the same relation up to a sign, $L_{\bar\pi}=-L_\pi^{\mathrm{adj}}$ with the adjugate on the right, between their Hecke operators $L_\pi$ at conjugate primes on the two-dimensional space of classes over $\Q(\sqrt{-11})$ that do not come from a base change from $\Q$, by comparing the two coefficient modules with the factors exchanged \cite[\S6.2, P11.2]{FGT}.

The computation behind \cref{prop:data} takes place in the Bianchi group. By \cref{lem:sign}, $H^1(\Gamma,W)$ is the $(-1)$-eigenspace of $\delta$ in $H^1(\Gamma^1,V_{27})$, and by Shapiro's lemma $H^1(\Gamma^1,V_{27})$ is the cohomology of $\PSL_2(\cO)$ with coefficients in the module of $V_{27}$-valued functions on $\mathbb{P}^1(\cO/2)$. The group $\PSL_2(\cO)$ has the presentation
\[
\bigl\langle A,B,U\bigm|B^2,\ (BA)^3,\ AUA^{-1}U^{-1},\ (BAU^{-1}BU)^3\bigr\rangle
\]
with $A=\bigl(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\bigr)$, $B=\bigl(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\bigr)$ and $U=\bigl(\begin{smallmatrix}1&w\\0&1\end{smallmatrix}\bigr)$, which goes back to Swan \cite{Swan} and which we take from \cite[\S2.2, (2.11)]{FGT}. A cocycle is determined by its values on the generators, subject to the linear conditions that the relations impose, as in \cite{SengunTorsion}, and the Hecke operators are computed from \eqref{eq:hecke}, the elements $h_i$ being written in the generators by the Euclidean algorithm in $\cO$, which is Euclidean for the norm.

\begin{proof}[Proof of \cref{thm:main} for $p=31$]
We verify the hypotheses of \cref{thm:criterion} for the eigenclass of \cref{prop:data}. \Cref{hyp:fixed} holds by \cref{prop:fixed}, applied to the four primes of norm $3$ and $5$ and the plane $V$. For \cref{hyp:image} take $v_1$ of norm $3$ and $v_2$ of norm $5$. Since $3^{28}=3^{-2}$ and $5^{28}=5^{-2}$ in $\F_{31}$, we get $a_{v_1}^2/3^{28}=16$ and $a_{v_2}^2/5^{28}=9$. So $r_1$ is a root of $r^2-14r+1$ and has order $16$ in $\F_{31^2}^\times$, and $r_2$ is a root of $r^2-7r+1=(r-10)(r-28)$ and has order $15$. Their least common multiple $240$ divides neither $30$ nor $32$. For \cref{hyp:inert} take $q_1=7$ and $q_2=13$. By \cref{tab:inert} the two values are $24=-7$, which is not a square modulo $31$, and $14=13^2$. \Cref{thm:criterion} gives a totally real extension $L/\Q$ with group $\SL_2(\F_{31})$, unramified outside $2$, $11$ and $31$.
\end{proof}

\begin{remark}\label{rem:doubling}
Four of the six dimensions of $H^1(\Gamma,W)$ carry the two systems of eigenvalues of the level $(1)$, each twice. Complex conjugation exchanges these two systems, whose eigenvalues at the primes of norm $3$ and $5$ generated by $-w$, $w-1$, $-1-w$ and $w-2$ are $(5,5,2,24)$ and $(5,5,24,2)$. The system \eqref{eq:data} does not occur at the level $(1)$, and $V$ is the remaining plane. On the plane $V$ the Hecke operators generate an algebra $\F_{31}[\nu]$ with $\nu\ne0$ and $\nu^2=0$, and the automorphism $C$ of \cref{prop:fixed}, which exchanges $T'_v$ and $T'_{\bar v}$ by \eqref{eq:CT}, sends $\nu$ to $-\nu$. Writing $T'_v=a_v+t_v\nu$ on $V$, we get $t_{\bar v}=-t_v$, so $t_v=0$ when $\bar v=v$. This is why the operators at the inert primes are scalars on $V$, as \cref{prop:data}\textup{(c)} records. For the restriction of an even representation of $G_\Q$, Calegari and Venkatesh deduce from \cite[Corollary~8.1.2]{CalegariVenkatesh}, assuming their multiplicity one conjecture \cite[Conjecture~2.2.9]{CalegariVenkatesh}, that the Hecke algebra modulo $p$ is larger than its residue field \cite[\S8.1.5.1]{CalegariVenkatesh}. Here the generalized eigenspace $V$ has dimension two and its eigenclasses form a line, so the Hecke algebra on $V$ is $\F_{31}[\nu]$.
\end{remark}

Scholze's theorem gives no information at the primes of the level, and \cref{thm:criterion} therefore says nothing about the ramification of $L$ at $2$. For that we use local--global compatibility at a prime different from $p$, and we follow the proof of \cite[Theorem~3.1.1]{ACC}. That theorem assumes that the residue characteristic of each place it treats splits in an imaginary quadratic subfield, so it does not reach the inert prime $2$. Its authors trace the assumption to the appeal to \cite[Theorem~2.3.3]{ACC} in the proof \cite[\S3.2]{ACC}. At $2$, Mok's classification and results of Dat, Helm, Kurinczuk and Moss and of Caraiani take the place of that appeal. Mok's classification is unconditional by \cite{MW16}, \cite{HalleckDube} and \cite{AGIKMS}.

\begin{proposition}\label{prop:two}
The inertia groups of $L/\Q$ at $2$ are cyclic of order $1$ or $31$. In particular $L/\Q$ is tamely ramified at $2$.
\end{proposition}

\begin{proof}
The prime $2$ is inert in $K$, and $L$ is cut out by a twist of the extension of $\rho_K$ by characters unramified at $2$. A finite subgroup of $\GL_2(\F_{31})$ whose elements are unipotent is a $31$-group, and is conjugate into the group of upper unitriangular matrices. So it suffices to show that every element of an inertia group $I$ at $(2)$ acts unipotently through $\rho_K$. We deduce this from a characteristic zero statement, in four steps.

First we pass to a neat level at which the coefficients are trivial. All later steps are carried out there with constant coefficients. Let $U'$ be the subgroup of $U$, the level group of the proof of \cref{prop:rhoK}, of matrices that are congruent to the identity modulo $31\cdot103\cdot\sqrt{-11}$; the prime $103$ splits in $K$, and the congruence modulo $\sqrt{-11}$ serves for the twist below. The subgroup $\Gamma'=\GL_2(K)\cap U'$ of $\Gamma^1$ acts trivially on $W$, and the restriction of the eigenclass to $\Gamma'$ is not zero. Indeed, the kernel of the restriction from $\Gamma^1$ is $H^1(\Gamma^1/\Gamma',W)$, and $\Gamma^1/\Gamma'$ is a product of groups among which are two copies of $\SL_2(\F_{31})$, one acting on each factor of $W=\Sym^{27}(\F_{31}^2)\otimes\Sym^{27}(\F_{31}^2)$ and trivially on the other. Neither factor has nonzero invariants. Let $H$ be the first copy and apply the inflation--restriction sequence to it. The inflation term vanishes because $W$ has no nonzero invariants under $H$. The restriction term consists of invariants in $H^1(H,W)=H^1(H,\Sym^{27}(\F_{31}^2))\otimes\Sym^{27}(\F_{31}^2)$, and there are none, because the second copy acts trivially on the first factor and without nonzero invariants on the second. Hence $H^1(\Gamma^1/\Gamma',W)=0$. Let $\eta$ be a character of $G_\Q$ of order $17$ and conductor $103$, with values in a finite extension of $\F_{31}$. Its role is that $\eta^2\ne1$ on the inertia groups above $103$, and any character of conductor $103$ and order greater than $2$ would serve. Let $\psi_K=\lambda\omega$ with $\lambda$ as in the proof of \cref{prop:rhoK}. Thus $\psi_K$ is a character of $G_K$, unramified outside $11$ and $31$, whose value at a geometric Frobenius element at $v$ is $\psi(v)$. On the eigenclass $T_v$ and $S_v$ have the eigenvalues $\kappa(\pi_v)a_v$ and $\kappa(\pi_v)^2\Nm(v)^{27}$, so the maximal ideal that it defines in the Hecke algebra of level $U'$ and trivial weight has the Galois representation $\rho_K^\vee\otimes\psi_K$ \cite[Theorem~2.3.5]{ACC}. The Teichm\"uller lift of $\eta\psi_K^{-1}$ is unramified at $2$ and trivial on the determinants of $U'$ at $11$, $31$ and $103$; at $11$, where $\psi_K$ is ramified, this is what the congruence modulo $\sqrt{-11}$ provides. Twisting by it \cite[Proposition~2.2.22]{ACC} therefore keeps the level and the trivial weight, and gives a maximal ideal whose Galois representation is $R=\rho_K^\vee\otimes\eta$ \cite[\S2.3.4]{ACC}. It is absolutely irreducible, and its restriction to an inertia group at either prime above $103$ is the scalar $\eta$.

Second, let $\widetilde G$ be the quasi-split unitary group in four variables attached to $K/\Q$, whose Siegel parabolic subgroup has Levi factor $\operatorname{Res}_{K/\Q}\GL_2$. Take the level for $\widetilde G$ to be the Iwahori subgroup at $2$, the principal congruence subgroup at $31$ and at $103$, the kernel of reduction modulo $\sqrt{-11}$ at $11$, and a hyperspecial subgroup elsewhere. It meets the Levi factor in $U'$, and it is neat and decomposed with respect to the Siegel parabolic subgroup. By \cite[Theorem~2.4.4]{ACC} the system of Hecke eigenvalues of $R$ occurs, through the unnormalized Satake transform, in the cohomology of the boundary of the locally symmetric space of $\widetilde G$, and by \cite[Proposition~2.2.15]{ACC} the associated four-dimensional representation of $G_K$ is
\[
\widetilde R=R\oplus R^{c,\vee}\omega^{-3}.
\]
We apply Scholze's theorem \cite[Theorem~4.3.1]{Scholze}, in the form of \cite[Theorem~3.11]{Hevesi}, with $\overline{S}_{\mathrm{bad}}=\{2,11,31,103\}$ and with the set $\overline{S}_{\mathrm{ram}}$ of \cite[Definition~3.4]{Hevesi} empty. That set consists of places of $\overline{S}_{\mathrm{bad}}$, chosen among those whose residue characteristic splits in an imaginary quadratic subfield, at which the level is of Iwahori type. The theorem shows that the Hecke algebra of this boundary cohomology is, up to a nilpotent ideal, a quotient of a finite flat $\Z_{31}$-algebra acting on cuspidal cohomological automorphic representations of $\widetilde G$ of the same level away from $31$. Hence there is such a representation $\widetilde\Pi$, with a vector fixed by the Iwahori subgroup at $2$, whose Galois representation $r(\widetilde\Pi)\colon G_K\to\GL_4(\overline{\Q}_{31})$ \cite[Theorem~2.3.3]{ACC} has reduction with semisimplification $\widetilde R$.

Third, the base change $\Pi$ of $\widetilde\Pi$ to $\GL_4$ over $K$ is cuspidal. By \cite[Theorem~2.3.3]{ACC} it is an isobaric sum of discrete conjugate self-dual representations, so by \cite[Th\'eor\`eme, p.~606]{MW89} its cuspidal support consists of twists $\mu\lvert\det\rvert^{s}$ of conjugate self-dual cuspidal representations $\mu$ of groups $\GL_m$ over $K$. Let $\theta$ be one of them, on $\GL_m$. At each infinite place the infinitesimal character of $\theta$ is part of that of $\Pi$, whose entries are distinct and lie in $\tfrac12+\Z$ \cite[Theorem~2.3.3]{ACC}, so $\theta'=\theta\lvert\det\rvert^{(m-4)/2}$ is cuspidal and regular algebraic. It therefore has a Galois representation $r(\theta')$ of dimension $m$ \cite[Theorem~2.3.2]{ACC}, and the shift by $(m-4)/2$ gives it the normalization of $r(\widetilde\Pi)$. At the places where everything is unramified, the Frobenius polynomial of $r(\widetilde\Pi)$ is the product of those of the $r(\theta')$. Hence $r(\widetilde\Pi)$ and the direct sum of the $r(\theta')$ have the same semisimplification, and the sum of the reductions of the $r(\theta')$ has semisimplification $\widetilde R$, whose two constituents are irreducible of dimension two. So no entry has $m$ odd, and either $\Pi$ is cuspidal or $m=2$ for two entries of the support. In the latter case either the two twisted entries $\theta'$ differ by a power of $\lvert\det\rvert$, and then the two constituents of $\widetilde R$ differ by a power of $\omega$, or each entry is conjugate self-dual up to such a twist, and then so is $R$. On an inertia group above $103$ the two constituents are the scalars $\eta$ and $\eta^{-1}$, and $\eta^c=\eta$ because $\eta$ is a character of $G_\Q$. Either relation would give $\eta^2=1$ there. This is the purpose of the twist by $\eta$.

Fourth, we pass to the prime $2$. The component $\widetilde\Pi_2$ has a vector fixed by an Iwahori subgroup, so it embeds in an unramified principal series \cite[Proposition~2.6]{Casselman}, and its semisimple Langlands parameter is therefore unramified, by a result of Dat, Helm, Kurinczuk and Moss \cite[Proposition~7.9]{DHKM}. Since $\Pi$ is cuspidal, the global parameter of $\widetilde\Pi$ in Mok's endoscopic classification \cite[Theorem~2.5.2]{Mok} is $\Pi$ itself, and the semisimple parameter of $\Pi$ at $(2)$ is the restriction of that of $\widetilde\Pi_2$. So it is unramified. Now $\Pi$ is cuspidal by the third step, it satisfies $\Pi^\vee\cong\Pi\circ c$ because it is a base change from $\widetilde G$ \cite[Theorem~2.3.3]{ACC}, and it is cohomological, being cuspidal with the regular infinitesimal character given there. So Caraiani's theorem \cite[Theorem~1.1]{Caraiani}, which holds at every place not above $31$, applies to $\Pi$ at $(2)$. The Galois representation of $\Pi$ in that theorem is the dual of $r(\widetilde\Pi)$ up to a power of the cyclotomic character, and its semisimplified Weil--Deligne representation at $(2)$ is therefore unramified, so every element of $I$ is unipotent on $r(\widetilde\Pi)$, hence on $\widetilde R$ and on $R$. As $\eta$ and $\psi_K$ are unramified at $2$, the elements of $I$ are unipotent on $\rho_K$.
\end{proof}

\subsection*{The prime 23}
We keep $K=\Q(\sqrt{-11})$, $w$ and the generators of the primes of norm $3$ and $5$, and take $p=23$, which splits in $K$. Let $\fp$ be the kernel of $\kappa\colon\cO\to\F_{23}$, $w\mapsto5$. Let $\fn=(13)$, a prime of $\cO$, and $k=15$. The primes $2$, $7$, $17$ and $19$ are inert in $K$. The space $H^1(\Gamma_0((13)),W_{15})$ has dimension $2$ over $\F_{23}$, and in a basis of it
\[
T'_{(-w)}=\begin{pmatrix}6&4\\0&6\end{pmatrix},\ \
T'_{(w-1)}=\begin{pmatrix}6&19\\0&6\end{pmatrix},\ \
T'_{(-1-w)}=\begin{pmatrix}19&18\\0&19\end{pmatrix},\ \
T'_{(w-2)}=\begin{pmatrix}19&5\\0&19\end{pmatrix},
\]
while $T'_{(q)}$ is the scalar $a_{(q)}=7$, $1$, $0$, $17$ for $q=2$, $7$, $17$, $19$. Each of the four matrices is its eigenvalue $6$ or $19$ plus a nonzero matrix of square zero, and the nilpotent parts at conjugate primes are again opposite. So the space contains exactly one line of Hecke eigenclasses, with $a_v=6$ at the primes of norm $3$ and $a_v=19$ at those of norm $5$. With a prime of $\cO$ above $65521$, which splits in $K$, in place of $\fp$, the group $H^1(\Gamma_0((13)),W_{15})$ vanishes, so the first cohomology of $\Gamma_0((13))$ with the corresponding coefficients in characteristic zero vanishes, as in \cref{prop:data}\textup{(d)}. The computation is the one described for $p=31$, with the module of $V_{15}$-valued functions on $\mathbb{P}^1(\cO/13)$, a set of $170$ points.

\begin{proof}[Proof of \cref{thm:main} for $p=23$]
We verify the hypotheses of \cref{thm:criterion} for this eigenclass. \Cref{hyp:fixed} holds by \cref{prop:fixed}, applied to the four primes of norm $3$ and $5$, with $V$ the whole space. For \cref{hyp:image} take $v_1$ of norm $3$ and $v_2$ of norm $5$. Since $3^{16}=13$ and $5^{16}=3$ in $\F_{23}$, we get $a_{v_1}^2/3^{16}=1$ and $a_{v_2}^2/5^{16}=13$. So $r_1$ is a root of $r^2+r+1$ and has order $3$, and $r_2$ is a root of $r^2-11r+1=(r-3)(r-8)$ and has order $11$. Their least common multiple $33$ divides neither $22$ nor $24$. For \cref{hyp:inert} take $q_1=2$ and $q_2=17$. Since $2^{16}=9$ and $17^{16}=2$ in $\F_{23}$, the two values are $7-18=12=9^2$ and $0-4=-4$, which is not a square modulo $23$. \Cref{thm:criterion} gives a totally real extension $L/\Q$ with group $\SL_2(\F_{23})$, unramified outside $11$, $13$ and $23$.
\end{proof}

\subsection*{The prime 29}
We take $\ell=7$, so $K=\Q(\sqrt{-7})$ and $\cO=\Z[w]$ with $w=(1+\sqrt{-7})/2$, and $p=29$, which splits in $K$. Let $\fp$ be the kernel of $\kappa\colon\cO\to\F_{29}$, $w\mapsto8$. Let $\fn=(13)$, a prime of $\cO$, and $k=21$. The primes of norm $2$ are generated by $w$ and $1-w$, those of norm $43$ by $-5-2w$ and $-7+2w$, and these four generators are squares modulo $\sqrt{-7}$. The primes $3$ and $17$ are inert in $K$. The space $H^1(\Gamma_0((13)),W_{21})$ has dimension $6$ over $\F_{29}$, and the characteristic polynomial of $T'_{(w)}$ on it is $(x-15)^2(x^2+22x+17)^2$, where $x^2+22x+17$ is irreducible over $\F_{29}$. Let $V$ be the generalized eigenspace of $T'_{(w)}$ for the eigenvalue $15$, a plane. The Hecke operators preserve $V$, and in a basis of it
\[
T'_{(w)}=\begin{pmatrix}15&1\\0&15\end{pmatrix},\ \
T'_{(1-w)}=\begin{pmatrix}15&28\\0&15\end{pmatrix},\ \
T'_{(-5-2w)}=\begin{pmatrix}2&7\\0&2\end{pmatrix},\ \
T'_{(-7+2w)}=\begin{pmatrix}2&22\\0&2\end{pmatrix},
\]
while $T'_{(q)}$ acts on $V$ as the scalar $a_{(q)}=10$, $9$ for $q=3$, $17$. Each of the four matrices is its eigenvalue $15$ or $2$ plus a nonzero matrix of square zero, and the nilpotent parts at conjugate primes are again opposite. So $V$ is the common generalized eigenspace of $T'_{(w)}$ and $T'_{(1-w)}$ for the eigenvalue $15$, and it contains exactly one line of Hecke eigenclasses, with $a_v=15$ at the primes of norm $2$ and $a_v=2$ at those of norm $43$. With a prime of $\cO$ above $65521$, which splits in $K$, in place of $\fp$, the group $H^1(\Gamma_0((13)),W_{21})$ vanishes, so the first cohomology of $\Gamma_0((13))$ with the corresponding coefficients in characteristic zero vanishes, as in \cref{prop:data}\textup{(d)}. The computation is the one described for $p=31$, with the module of $V_{21}$-valued functions on $\mathbb{P}^1(\cO/13)$, a set of $170$ points, and with the presentation
\[
\bigl\langle A,B,U\bigm|B^2,\ (BA)^3,\ AUA^{-1}U^{-1},\ (BAU^{-1}BU)^2\bigr\rangle
\]
of $\PSL_2(\cO)$, with $A$, $B$ and $U$ as for $p=31$, which we take from \cite[\S2.2, (2.10)]{FGT}.

\begin{proof}[Proof of \cref{thm:main} for $p=29$]
We verify the hypotheses of \cref{thm:criterion} for this eigenclass. \Cref{hyp:fixed} holds by \cref{prop:fixed}, applied to the two primes of norm $2$ and the plane $V$. For \cref{hyp:image} take $v_1$ of norm $2$ and $v_2$ of norm $43$. Since $2^{22}=5$ and $43^{22}=6$ in $\F_{29}$, we get $a_{v_1}^2/2^{22}=16$ and $a_{v_2}^2/43^{22}=20$. So $r_1$ is a root of $r^2-14r+1$ and has order $15$ in $\F_{29^2}^\times$, and $r_2$ is a root of $r^2-18r+1=(r-23)(r-24)$ and has order $7$. Their least common multiple $105$ divides neither $28$ nor $30$. For \cref{hyp:inert} take $q_1=3$ and $q_2=17$. Since $3^{22}=22$ and $17^{22}=-1$ in $\F_{29}$, the two values are $10-15=24=13^2$ and $9+2=11$, which is not a square modulo $29$. \Cref{thm:criterion} gives a totally real extension $L/\Q$ with group $\SL_2(\F_{29})$, unramified outside $7$, $13$ and $29$.
\end{proof}

\section{Lifting to characteristic zero}\label{sec:tower}

Let $p$ be a prime of \cref{thm:main}, and let $\bar\rho\colon G_\Q\to\SL_2(\F_p)$ be the surjection with kernel $\Gal(\Qbar/L)$ given by \cref{thm:main}.

\begin{proof}[Proof of \cref{cor:tower}]
We follow the proof of \cite[Corollary~5.1]{Karabiyik}. By Ramakrishna's theorem \cite[Corollary~1(a)]{Ramakrishna}, which requires only that $\bar\rho$ be surjective and the characteristic be at least $7$, there is a continuous lift $\rho\colon G_\Q\to\SL_2(\Z_p)$ of $\bar\rho$ that is unramified outside a finite set of primes. Its image is a closed subgroup of $\SL_2(\Z_p)$ that maps onto $\SL_2(\F_p)$, so it is all of $\SL_2(\Z_p)$ by a lemma of Serre \cite[IV-23, Lemma~3]{SerreAbelian}. The matrix $\rho(c)$ satisfies $\rho(c)^2=I$ and $\rho(c)\equiv I\pmod{p}$, so $\rho(c)+I$ is invertible and $\rho(c)=I$. Let $L_m$ be the field cut out by the reduction of $\rho$ modulo $p^m$.
\end{proof}

\begin{remark}\label{rem:calegari}
No lift of $\bar\rho$ to characteristic zero is geometric with distinct Hodge--Tate weights. More precisely, let $\rho\colon G_\Q\to\GL_2(\overline{\Q}_p)$ be continuous, unramified outside finitely many primes, with residual representation $\bar\rho$. Then $\rho$ is not potentially semistable at $p$ with distinct Hodge--Tate weights. Indeed, Calegari's theorem \cite[Theorem~1.1]{CalegariEvenII} would otherwise make $\rho$ modular, hence odd, whereas $\det\rho(c)\equiv\det\bar\rho(c)=1$. That theorem requires $p>7$, that $\bar\rho$ be absolutely irreducible and not dihedral, which holds since its image is $\SL_2(\F_p)$, and that the restriction of $\bar\rho$ to a decomposition group at $p$ not be a twist of an extension of the trivial character by $\omega$. Such a twist has determinant $\chi^2\omega$ for a character $\chi$, while $\det\bar\rho=1$, and this is impossible on the inertia group at $p$. There $\chi$ is a power $\omega^j$ of $\omega$, and $\omega^{2j+1}\ne1$ because the order $p-1$ of $\omega$ is even. This is the argument used in the proofs of \cite[Corollary~1]{Ramakrishna} and of \cite[Corollary~5.5]{CalegariEvenII}. So the condition holds whatever the restriction of $\bar\rho$ to the decomposition group at $p$ is.
\end{remark}

\addtocontents{toc}{\protect\setcounter{tocdepth}{0}}
\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}\addcontentsline{toc}{section}{Use of AI}
The AI models Claude Fable~5.2 (Anthropic) and GPT-6.3 Astra (OpenAI) were used throughout the research, checking and writing of this work. The author takes full responsibility for its content.

\subsection*{Data availability}
The programs and data used in this paper, with instructions for rerunning them, are deposited at Zenodo~\cite{Record}.

\bibliographystyle{amsalpha}
\bibliography{refs}

\end{document}